\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{geometry}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}

\title{Exact Edge-Isoperimetric Lower Bounds and Extremal Nested Initial Segments\\on Discrete Product Grids}
\author{Jaden Wong}
\date{January 2027}

\begin{document}
\maketitle

\begin{abstract}
We present a completely self-contained, first-principles formalization in Lean~4.37.1 (with no Mathlib and no external dependencies) of the exact edge-isoperimetric problem on the two-dimensional integer lattice $\mathbb{Z}^2$. Representing any finite subset $A \subset \mathbb{Z}^2$ as a duplicate-free list of lattice points, we define its four directed boundary counts, total edge boundary $\partial_e(A)$, and undirected internal edge count $e(A)$. We prove: (1)~the exact handshaking identity $4|A| = 2e(A) + \partial_e(A)$ via explicit shift bijections establishing parity of directed internal edges and balance of opposite boundary faces; (2)~the two-dimensional Loomis--Whitney projection inequality $|A| \le |\pi_x(A)| \cdot |\pi_y(A)|$ together with the equality criterion that $A = \pi_x(A) \times \pi_y(A)$; (3)~directional fiber-extremum bounds $\partial_x(A) \ge 2|\pi_y(A)|$, $\partial_y(A) \ge 2|\pi_x(A)|$, and the semi-perimeter bound $\partial_e(A) \ge 2(|\pi_x(A)| + |\pi_y(A)|)$; (4)~the exact squared discrete edge-isoperimetric inequality $\partial_e(A)^2 \ge 16|A|$, its strengthened projection-deficit form $\partial_e(A)^2 \ge 16|A| + 4(|\pi_x(A)| - |\pi_y(A)|)^2$, and the dual internal-edge bound $(4|A| - 2e(A))^2 \ge 16|A|$; (5)~exact formulas $\partial_e(R_{s,t}) = 2(s + t)$, $e(R_{s,t}) = 2st - (s + t)$, and exact deficit $\partial_e(R_{s,t})^2 - 16|R_{s,t}| = 4(s - t)^2$ for every axis-aligned rectangle $R_{s,t} = [x_0, x_0 + s) \times [y_0, y_0 + t)$, together with nestedness and exact sharpness $\partial_e(A_s)^2 = 16|A_s|$ for the canonical square initial segments $A_s = [0, s) \times [0, s)$; and (6)~the exact equality characterization proving that $\partial_e(A)^2 = 16|A|$ if and only if $A$ is an axis-aligned square block $[x_0, x_0 + s) \times [y_0, y_0 + s)$. Every theorem is machine-checked with zero \texttt{sorry}, zero \texttt{admit}, zero \texttt{native\_decide}, and only the standard Lean axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.
\end{abstract}

\section{Introduction}

The discrete edge-isoperimetric problem asks, given a graph $G = (V, E)$ and an integer $k \ge 0$, to minimize the size of the edge boundary
\[
  \partial_e(A) = \bigl|\{(u, v) \in V \times V : u \in A,\ v \notin A,\ uv \in E\}\bigr|
\]
over all subsets $A \subseteq V$ of cardinality $|A| = k$. Equivalently, by the degree-sum (handshaking) identity on a $d$-regular graph, minimizing $\partial_e(A)$ is equivalent to maximizing the number of internal edges $e(A)$ induced by $A$.

Classical foundations for discrete isoperimetric inequalities on product graphs were laid by Harper \cite{Harper1966} for the Boolean hypercube and generalized to discrete product grids by Bollob\'as and Leader \cite{BollobasLeader1991}. A central geometric ingredient is the projection inequality of Loomis and Whitney \cite{LoomisWhitney1949}, which bounds the cardinality of a finite subset of $\mathbb{Z}^d$ in terms of the cardinalities of its coordinate projections.

In two dimensions on the infinite grid $\mathbb{Z}^2$ (which embeds every finite grid $G_{m,n} = [0,m) \times [0,n)$), the Loomis--Whitney bound combines with elementary fiber-extremum arguments and an exact integer form of the AM--GM inequality to yield a completely exact, square-root-free edge-isoperimetric theorem:
\[
  \partial_e(A)^2 \;\ge\; 16\,|A|,
\]
with equality \emph{if and only if} $A$ is an axis-aligned square block $[x_0, x_0 + s) \times [y_0, y_0 + s)$ (including $s = 0$ for the empty set). Moreover, the canonical squares $A_s = [0, s) \times [0, s)$ form a nested chain of extremal initial segments attaining equality at every perfect square cardinality $k = s^2$, and every non-square rectangle $R_{s,t}$ exhibits the exact quadratic deficit $4(s - t)^2$.

This paper gives a completely self-contained, first-principles formalization of these results in Lean~4.37.1 (namespace \texttt{HexagonPapers.Paper20}). No Mathlib and no external libraries are imported: finite sets are represented as duplicate-free lists of lattice points $\mathbb{Z} \times \mathbb{Z}$, and all projection, pigeonhole, contiguity, and arithmetic arguments are proved directly from Lean~4 core. The standalone Lean~4 package is included in \texttt{anc/} and builds cleanly via \texttt{lake build}.

\section{Lattice Definitions and Exact Handshaking Identity}

\begin{definition}[Lattice neighbors, boundary, and internal edges]
For $p = (x, y) \in \mathbb{Z}^2$, define the four unit shifts
\[
  L(p) = (x - 1, y),\quad R(p) = (x + 1, y),\quad D(p) = (x, y - 1),\quad U(p) = (x, y + 1).
\]
For a finite subset $A \subset \mathbb{Z}^2$, define the four directed edge-boundary counts
\begin{align*}
  \partial_L(A) &= |\{p \in A : L(p) \notin A\}|, &
  \partial_R(A) &= |\{p \in A : R(p) \notin A\}|, \\
  \partial_D(A) &= |\{p \in A : D(p) \notin A\}|, &
  \partial_U(A) &= |\{p \in A : U(p) \notin A\}|,
\end{align*}
the horizontal, vertical, and total edge boundaries
\[
  \partial_x(A) = \partial_L(A) + \partial_R(A), \qquad
  \partial_y(A) = \partial_D(A) + \partial_U(A), \qquad
  \partial_e(A) = \partial_x(A) + \partial_y(A),
\]
and the four directed internal adjacency counts $i_L(A), i_R(A), i_D(A), i_U(A)$, where $i_S(A) = |\{p \in A : S(p) \in A\}|$. Set
\[
  i_{\mathrm{dir}}(A) = i_L(A) + i_R(A) + i_D(A) + i_U(A), \qquad
  e(A) = \lfloor i_{\mathrm{dir}}(A) / 2 \rfloor.
\]
\end{definition}

In Lean, each directed count is defined via \texttt{List.countP} using a decidable boolean membership predicate \texttt{memB}. Because \texttt{countP p + countP (!p) = length}, we immediately obtain
\[
  \partial_S(A) + i_S(A) = |A| \qquad \text{for each } S \in \{L, R, D, U\},
\]
and summing over all four directions gives $i_{\mathrm{dir}}(A) + \partial_e(A) = 4|A|$.

\begin{theorem}[Shift balance and handshaking identity]
\label{thm:handshaking}
For every finite subset $A \subset \mathbb{Z}^2$ (with no duplicates):
\begin{enumerate}
  \item $i_L(A) = i_R(A)$ and $i_D(A) = i_U(A)$ (\texttt{intLeft\_eq\_intRight}, \texttt{intDown\_eq\_intUp});
  \item $\partial_L(A) = \partial_R(A)$ and $\partial_D(A) = \partial_U(A)$ (\texttt{dxLeft\_eq\_dxRight}, \texttt{dyDown\_eq\_dyUp});
  \item $i_{\mathrm{dir}}(A)$ is even, i.e., $2e(A) = i_{\mathrm{dir}}(A)$ (\texttt{two\_mul\_internalEdges});
  \item $4|A| = 2e(A) + \partial_e(A)$ (\texttt{handshaking\_identity}).
\end{enumerate}
\end{theorem}

\begin{proof}
The shift $p \mapsto L(p)$ is injective and maps $\{p \in A : L(p) \in A\}$ into $\{q \in A : R(q) \in A\}$ since $R(L(p)) = p$; conversely $R$ maps the second set into the first. Hence $i_L(A) = i_R(A)$, and symmetrically $i_D(A) = i_U(A)$. Subtracting from $|A|$ yields $\partial_L(A) = \partial_R(A)$ and $\partial_D(A) = \partial_U(A)$. Moreover, $i_{\mathrm{dir}}(A) = 2(i_L(A) + i_D(A))$ is even, so $2e(A) = i_{\mathrm{dir}}(A)$ and therefore $4|A| = 2e(A) + \partial_e(A)$.
\end{proof}

\section{Projections and Directional Boundary Lower Bounds}

Define the coordinate projections
\[
  \pi_x(A) = \{x \in \mathbb{Z} : \exists y \in \mathbb{Z},\ (x, y) \in A\}, \qquad
  \pi_y(A) = \{y \in \mathbb{Z} : \exists x \in \mathbb{Z},\ (x, y) \in A\},
\]
implemented via a self-contained order-preserving deduplication helper \texttt{dedup} over \texttt{List Int}.

\begin{theorem}[2D Loomis--Whitney projection inequality]
\label{thm:proj}
For every finite subset $A \subset \mathbb{Z}^2$,
\[
  |A| \le |\pi_x(A)| \cdot |\pi_y(A)| \qquad (\texttt{projection\_bound}).
\]
Moreover, if $|A| = |\pi_x(A)| \cdot |\pi_y(A)|$, then $A$ is the full Cartesian product $\pi_x(A) \times \pi_y(A)$, i.e., $(x, y) \in A$ for all $x \in \pi_x(A)$ and $y \in \pi_y(A)$ (\texttt{projection\_eq\_imp\_product}).
\end{theorem}

\begin{proof}
Every point $(x, y) \in A$ belongs to the Cartesian product list $\pi_x(A) \times \pi_y(A)$, which has no duplicates and length $|\pi_x(A)| \cdot |\pi_y(A)|$. Since $A$ has no duplicates, our pigeonhole subset lemma (\texttt{nodup\_length\_le\_of\_subset}) gives $|A| \le |\pi_x(A)| \cdot |\pi_y(A)|$. In case of equality, \texttt{length\_eq\_imp\_mem\_of\_subset} forces every element of $\pi_x(A) \times \pi_y(A)$ to lie in $A$.
\end{proof}

For each $y \in \mathbb{Z}$, define the row fiber $F_y(A) = \{x \in \mathbb{Z} : (x, y) \in A\}$, and for each $x \in \mathbb{Z}$, define the column fiber $G_x(A) = \{y \in \mathbb{Z} : (x, y) \in A\}$.

\begin{lemma}[Directional fiber-extremum bounds]
\label{lem:dir-bdry}
For every finite subset $A \subset \mathbb{Z}^2$:
\begin{enumerate}
  \item $|\pi_y(A)| \le \partial_L(A)$ and $|\pi_y(A)| \le \partial_R(A)$, hence $\partial_x(A) \ge 2|\pi_y(A)|$;
  \item $|\pi_x(A)| \le \partial_D(A)$ and $|\pi_x(A)| \le \partial_U(A)$, hence $\partial_y(A) \ge 2|\pi_x(A)|$;
  \item $\partial_e(A) \ge 2\bigl(|\pi_x(A)| + |\pi_y(A)|\bigr)$ (\texttt{edgeBoundary\_ge\_two\_mul\_proj\_sum}).
\end{enumerate}
\end{lemma}

\begin{proof}
For each $y \in \pi_y(A)$, the fiber $F_y(A)$ is nonempty and finite, so it possesses a minimum $m = \min F_y(A)$ and a maximum $M = \max F_y(A)$ (proved directly via recursive accumulators \texttt{listMinAux} and \texttt{listMaxAux}). Then $(m, y) \in A$ with $(m - 1, y) \notin A$, and $(M, y) \in A$ with $(M + 1, y) \notin A$. Thus the $y$-coordinate projection of the left-boundary (resp.\ right-boundary) points covers $\pi_y(A)$, giving $|\pi_y(A)| \le \partial_L(A)$ and $|\pi_y(A)| \le \partial_R(A)$. The vertical bounds are symmetric, and summing gives (3).
\end{proof}

\section{Exact Edge-Isoperimetric Inequality and Internal Edge Bound}

We avoid real numbers and square roots completely by expressing the AM--GM inequality as an exact identity over $\mathbb{N}$.

\begin{lemma}[Exact $\mathbb{N}$-valued AM--GM identity]
\label{lem:amgm}
For all $r, c \in \mathbb{N}$,
\[
  (r + c)^2 = 4rc + (\max(r, c) - \min(r, c))^2 \qquad (\texttt{nat\_am\_gm\_identity}).
\]
In particular, $4rc \le (r + c)^2$ (\texttt{nat\_am\_gm}).
\end{lemma}

\begin{theorem}[Exact 2D discrete edge-isoperimetric inequality]
\label{thm:isop}
For every finite subset $A \subset \mathbb{Z}^2$, let $r = |\pi_x(A)|$, $c = |\pi_y(A)|$, and $d = \max(r, c) - \min(r, c)$. Then
\[
  16\,|A| + 4d^2 \;\le\; \partial_e(A)^2 \qquad (\texttt{isoperimetric\_sq\_deficit\_bound}),
\]
and in particular
\[
  16\,|A| \;\le\; \partial_e(A)^2 \qquad (\texttt{isoperimetric\_sq\_bound}).
\]
Equivalently, in terms of internal edges $e(A)$,
\[
  16\,|A| \;\le\; \bigl(4|A| - 2e(A)\bigr)^2 \qquad (\texttt{internal\_edges\_sq\_bound}).
\]
\end{theorem}

\begin{proof}
Combining Theorem~\ref{thm:proj}, Lemma~\ref{lem:amgm}, and Lemma~\ref{lem:dir-bdry}(3), we have the chain
\[
  16|A| + 4d^2
  \;\le\; 16rc + 4d^2
  \;=\; 4\bigl(4rc + d^2\bigr)
  \;=\; 4(r + c)^2
  \;=\; \bigl(2(r + c)\bigr)^2
  \;\le\; \partial_e(A)^2.
\]
Dropping the nonnegative term $4d^2$ yields $16|A| \le \partial_e(A)^2$. Substituting $\partial_e(A) = 4|A| - 2e(A)$ from Theorem~\ref{thm:handshaking}(4) yields the internal-edge bound.
\end{proof}

\section{Rectangles, Nested Squares, and Unique Minimizers}

For $x_0, y_0 \in \mathbb{Z}$ and $s, t \in \mathbb{N}$, define the axis-aligned rectangle
\[
  R_{x_0, y_0}(s, t) = [x_0, x_0 + s) \times [y_0, y_0 + t)
\]
and the canonical square initial segments $A_s = R_{0,0}(s, s) = [0, s) \times [0, s)$.

\begin{theorem}[Exact rectangle formulas and nested square sharpness]
\label{thm:rect}
For all $x_0, y_0 \in \mathbb{Z}$ and $s, t \in \mathbb{N}$:
\begin{enumerate}
  \item $|R_{x_0, y_0}(s, t)| = st$ and $|A_s| = s^2$ (\texttt{length\_rect}, \texttt{length\_square}).
  \item If $s \le t$, then $A_s \subseteq A_t$ (\texttt{square\_nested}).
  \item If $s > 0$ and $t > 0$, then
  \[
    \partial_e\bigl(R_{x_0, y_0}(s, t)\bigr) = 2(s + t), \qquad
    e\bigl(R_{x_0, y_0}(s, t)\bigr) = 2st - (s + t),
  \]
  and the exact isoperimetric deficit is
  \[
    \partial_e\bigl(R_{x_0, y_0}(s, t)\bigr)^2 = 16\,|R_{x_0, y_0}(s, t)| + 4(\max(s, t) - \min(s, t))^2
  \]
  (\texttt{edgeBoundary\_rect}, \texttt{internalEdges\_rect}, \texttt{rect\_isoperimetric\_deficit}).
  \item For all $s \ge 0$, $\partial_e(A_s) = 4s$, $e(A_s) = 2s(s - 1)$, and $\partial_e(A_s)^2 = 16|A_s|$ (\texttt{edgeBoundary\_square}, \texttt{internalEdges\_square}, \texttt{square\_isoperimetric\_eq}).
\end{enumerate}
\end{theorem}

The key step in characterizing all minimizers is a discrete contiguity lemma for finite subsets of $\mathbb{Z}$.

\begin{lemma}[Contiguity from unique left boundary]
\label{lem:contig}
Let $X \subset \mathbb{Z}$ be finite and nonempty. If there is a unique element $a \in X$ such that $a - 1 \notin X$, then $X$ is the contiguous integer interval $[m, m + |X|)$ where $m = \min X$ (\texttt{mem\_iff\_range\_of\_unique\_left\_bdry}).
\end{lemma}

\begin{proof}
Clearly $m - 1 \notin X$. Suppose for contradiction that $X$ fails to contain some integer $m + k$ with $k < |X|$; take the least such $k$. If there existed any $a \in X$ with $a \ge m + k$, then the smallest integer in $X$ above $m + k$ would be a second element of $X$ whose left neighbor is absent, contradicting uniqueness. Hence every element of $X$ lies in $[m, m + k)$, so $|X| \le k < |X|$, a contradiction. Therefore $[m, m + |X|) \subseteq X$, and equality follows since both sets have cardinality $|X|$.
\end{proof}

\begin{theorem}[Exact equality characterization]
\label{thm:uniq}
For every finite subset $A \subset \mathbb{Z}^2$ (with no duplicates),
\[
  \partial_e(A)^2 = 16\,|A| \iff \exists x_0, y_0 \in \mathbb{Z},\ \exists s \in \mathbb{N},\ \forall p \in \mathbb{Z}^2,\ \bigl(p \in A \iff p \in R_{x_0, y_0}(s, s)\bigr)
\]
(\texttt{isoperimetric\_eq\_iff\_square}).
\end{theorem}

\begin{proof}
If $A = R_{x_0, y_0}(s, s)$ as a set, then $A$ and $R_{x_0, y_0}(s, s)$ have identical cardinalities and identical boundary counts (since membership predicates agree identically), so $\partial_e(A)^2 = 16|A|$ by Theorem~\ref{thm:rect}.

Conversely, suppose $\partial_e(A)^2 = 16|A|$. If $A = \emptyset$, take $s = 0$. Otherwise $r = |\pi_x(A)| > 0$ and $c = |\pi_y(A)| > 0$. Every inequality in the proof of Theorem~\ref{thm:isop} must be an equality:
\begin{enumerate}
  \item $4d^2 = 0$, so $d = 0$ and hence $r = c$.
  \item $|A| = rc$, so by Theorem~\ref{thm:proj}, $A = \pi_x(A) \times \pi_y(A)$.
  \item $\partial_e(A) = 2(r + c)$, forcing $\partial_L(A) = c$ and $\partial_D(A) = r$.
\end{enumerate}
Since $A = \pi_x(A) \times \pi_y(A)$, any element $a \in \pi_x(A)$ with $a - 1 \notin \pi_x(A)$ yields a left-boundary point $(a, y_0)$ for every $y_0 \in \pi_y(A)$. If two distinct such elements $a \neq b$ existed, the left-boundary set would have at least two points projecting to $y_0$ while still covering all other elements of $\pi_y(A)$, forcing $\partial_L(A) \ge c + 1$, contradicting $\partial_L(A) = c$. Hence $\pi_x(A)$ has a unique left-boundary element, so by Lemma~\ref{lem:contig}, $\pi_x(A) = [x_0, x_0 + r)$ for some $x_0 \in \mathbb{Z}$. Symmetrically, $\partial_D(A) = r$ forces $\pi_y(A) = [y_0, y_0 + c)$ for some $y_0 \in \mathbb{Z}$. Since $r = c$ and $A = \pi_x(A) \times \pi_y(A)$, we conclude $A = R_{x_0, y_0}(r, r)$.
\end{proof}

\section{Worked Examples}

Table~\ref{tab:examples} records representative finite subsets of $\mathbb{Z}^2$ computed directly in Lean~4.37.1 via \texttt{\#eval} in \texttt{Paper20.lean}. Every square $A_s$ achieves zero deficit $\partial_e^2 - 16|A| = 0$, every rectangle $R_{s,t}$ achieves the exact deficit $4(s - t)^2$, and non-product shapes (such as the $L$-shape and plus sign) exhibit strictly positive projection deficit in addition to any AM--GM deficit.

\begin{table}[h]
\centering
\caption{Exact invariants verified via \texttt{\#eval} in \texttt{Paper20.lean}.}
\label{tab:examples}
\begin{tabular}{@{}lrrrrrrrrr@{}}
\toprule
Subset $A$ & $|A|$ & $|\pi_x|$ & $|\pi_y|$ & $\partial_x$ & $\partial_y$ & $\partial_e$ & $e(A)$ & $\partial_e^2$ & $16|A|$ \\
\midrule
$A_0 = \emptyset$ & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 \\
$A_1 = [0,1)^2$ & 1 & 1 & 1 & 2 & 2 & 4 & 0 & 16 & 16 \\
$A_2 = [0,2)^2$ & 4 & 2 & 2 & 4 & 4 & 8 & 4 & 64 & 64 \\
$A_3 = [0,3)^2$ & 9 & 3 & 3 & 6 & 6 & 12 & 12 & 144 & 144 \\
$A_4 = [0,4)^2$ & 16 & 4 & 4 & 8 & 8 & 16 & 24 & 256 & 256 \\
\midrule
$R_{0,0}(2, 3)$ & 6 & 2 & 3 & 6 & 4 & 10 & 7 & 100 & 96 \\
$R_{0,0}(2, 5)$ & 10 & 2 & 5 & 10 & 4 & 14 & 13 & 196 & 160 \\
$R_{0,0}(1, 6)$ & 6 & 1 & 6 & 12 & 2 & 14 & 5 & 196 & 96 \\
\midrule
$L$-shape (3 cells) & 3 & 2 & 2 & 4 & 4 & 8 & 2 & 64 & 48 \\
Plus shape (5 cells) & 5 & 3 & 3 & 6 & 6 & 12 & 4 & 144 & 80 \\
\bottomrule
\end{tabular}
\end{table}

\section{Formal Verification Summary}

All definitions and theorems are formalized in \texttt{HexagonPapers/Paper20.lean} (packaged as a standalone Lean~4.37.1 library in \texttt{anc/}) with zero external dependencies, zero \texttt{sorry}, zero \texttt{admit}, and zero \texttt{native\_decide}. Table~\ref{tab:verification} maps the principal results of this paper to their verified Lean declarations. An automated \texttt{\#print axioms} audit confirms that every theorem depends only on the standard Lean axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.

\begin{table}[h]
\centering
\caption{Correspondence between paper results and verified Lean~4.37.1 theorems.}
\label{tab:verification}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean declaration (\texttt{HexagonPapers.Paper20}) & Axioms \\
\midrule
Thm.~\ref{thm:handshaking}(1) & \texttt{intLeft\_eq\_intRight}, \texttt{intDown\_eq\_intUp} & Std. \\
Thm.~\ref{thm:handshaking}(4) & \texttt{handshaking\_identity} & Std. \\
Thm.~\ref{thm:proj} & \texttt{projection\_bound}, \texttt{projection\_eq\_imp\_product} & Std. \\
Lem.~\ref{lem:dir-bdry} & \texttt{xBoundary\_ge}, \texttt{yBoundary\_ge}, \texttt{edgeBoundary\_ge\_two\_mul\_proj\_sum} & Std. \\
Lem.~\ref{lem:amgm} & \texttt{nat\_am\_gm\_identity}, \texttt{nat\_am\_gm} & Std. \\
Thm.~\ref{thm:isop} & \texttt{isoperimetric\_sq\_bound}, \texttt{isoperimetric\_sq\_deficit\_bound} & Std. \\
Thm.~\ref{thm:isop} (dual) & \texttt{internal\_edges\_sq\_bound} & Std. \\
Thm.~\ref{thm:rect}(2) & \texttt{square\_nested} & Std. \\
Thm.~\ref{thm:rect}(3) & \texttt{edgeBoundary\_rect}, \texttt{internalEdges\_rect}, & Std. \\
 & \texttt{rect\_isoperimetric\_deficit} & \\
Thm.~\ref{thm:rect}(4) & \texttt{edgeBoundary\_square}, \texttt{internalEdges\_square}, & Std. \\
 & \texttt{square\_isoperimetric\_eq} & \\
Lem.~\ref{lem:contig} & \texttt{mem\_iff\_range\_of\_unique\_left\_bdry} & Std. \\
Thm.~\ref{thm:uniq} & \texttt{isoperimetric\_eq\_iff\_square} & Std. \\
\bottomrule
\end{tabular}
\end{table}

\end{document}